\documentclass[11pt,letterpaper]{article}
\usepackage[textwidth=6.04in,textheight=9.04in,centering,headsep=15pt,headheight=23pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}
\usepackage{microtype,booktabs,enumitem,fancyhdr,titlesec,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds}
\definecolor{ink}{HTML}{153448}
\definecolor{teal}{HTML}{006B63}
\definecolor{rust}{HTML}{AA411A}
\definecolor{gold}{HTML}{905C06}
\definecolor{soft}{HTML}{B6C9D0}
\definecolor{slate}{HTML}{385366}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Erd\H os--Moser problem},
 pdfsubject={A polynomial saving for transitive subtournaments}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{soft}\leaders\hrule height .45pt\hfill}}

\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\color{teal}\thepage}\renewcommand{\headrule}{}}
\titleformat{\section}{\Large\color{ink}\bfseries}{\textcolor{teal}{\thesection.}}{.52em}{}
\titlespacing*{\section}{0pt}{10pt plus 2pt}{7pt}
\titleformat{\subsection}{\large\color{ink}\bfseries}{\thesubsection.}{.48em}{}
\titlespacing*{\subsection}{0pt}{9pt}{5pt}
\newtheoremstyle{chain}{8pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{chain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Nout}{N^+}
\newcommand{\topic}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\lead}[1]{\par\noindent{\small\sffamily\bfseries\color{teal}\MakeUppercase{#1}}\par\nobreak\smallskip}
\newcommand{\figtext}[1]{\par\smallskip\noindent\begin{minipage}{.97\linewidth}\small\color{slate}#1\end{minipage}\par}
\newcommand{\figuretag}[1]{{\bfseries\color{ink}Figure #1.}\enspace}
\newcommand{\gain}{\operatorname{gain}}
\newcommand{\longto}{\longrightarrow}
\setlist{nosep,leftmargin=1.95em}
\tikzset{edge/.style={-{Stealth[length=5pt,width=4pt]},line width=.8pt,draw=ink},
 vtx/.style={circle,minimum size=20pt,inner sep=0pt,draw=ink,fill=ink!3,text=ink},
 miss/.style={vtx,draw=rust,fill=rust!7,text=rust},
 av/.style={circle,inner sep=0pt,minimum size=21pt,fill=teal!7,draw=teal,text=teal},
 bv/.style={circle,inner sep=0pt,minimum size=21pt,fill=rust!6,draw=rust,text=rust},
 lab/.style={font=\small,text=ink}}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{4pt}
\setlength{\belowdisplayshortskip}{4pt}
\thispagestyle{opening}
\phantomsection\addcontentsline{toc}{part}{Part I. The qualitative bound}
\begin{center}
{\small\sffamily\bfseries\color{teal} RESEARCH DRAFT\quad$\cdot$\quad JANUARY 1, 2027}\par
\vspace{8pt}
{\fontsize{22}{25}\selectfont\bfseries\color{ink}The Erd\H os--Moser problem\\[3pt]\par}
\end{center}
\begin{quotation}\small
\noindent\textsc{Abstract.}
Let $f(k)$ be the least order of a tournament that guarantees a transitive $k$-set. We first prove $f(k)=o(2^k)$ by studying vertices that fail to extend a long chain in precisely two places. We arrange the missed pairs in an array and lengthen the chain using two lists or a reverse diagonal. We then use three exceptional positions to repeat a fixed construction and obtain $f(k)\ll 2^k/k^c$ for an absolute $c>0$.
\end{quotation}

\lead{Part I\quad The qualitative bound}
\section{Seven vertices and fifteen}\label{intro}
There is a tournament on seven vertices with no transitive subtournament of order four. On $\mathbb Z/7\mathbb Z$, put $x\to y$ if $y-x\in\{1,2,4\}$. The out-neighbours of $0$ form the cycle $1\to2\to4\to1$, and the same holds at every vertex by translation. The first vertex of a transitive four-set would have to beat a transitive triple.

Erd\H os and Moser~\cite[p.~127]{EM} asked whether one could do the same on fifteen vertices and avoid a transitive five-set. The numbers seven and fifteen come from a particularly simple argument.

A \emph{tournament} is an orientation of a complete graph. We call a transitive subtournament a \emph{chain}, and write its vertices in the unique order in which all edges point forwards. Let $f(k)$ be the least $n$ for which every tournament on $n$ vertices contains a $k$-chain. We can place a vertex before a chain of its out-neighbours or after a chain of its in-neighbours. Thus Stearns's argument~\cite{Stearns} gives
\begin{equation}\label{stearns}
  f(k)\le 2f(k-1),\qquad f(1)=1,\qquad f(k)\le 2^{k-1}.
\end{equation}
Indeed, of the $2f(k-1)-1$ neighbours of any vertex at least $f(k-1)$ are on the same side.

Reid and Parker~\cite{RP} answered the fifteen-vertex question by proving $f(5)=14$. Thus $f(k)\le(7/8)2^{k-1}$ for $k\ge5$. One can improve the constant further, for instance by starting at $f(7)\le47$~\cite{NMH}. Any single improvement at a fixed value of $k$ propagates through~\eqref{stearns} as a fixed factor. We prove that the factor tends to zero.

\begin{theorem}\label{main}
For the Erd\H os--Moser problem on tournaments we have
\[
                    f(k)=o(2^k).
\]
\end{theorem}

\noindent
In other words, for every fixed integer $b$, every sufficiently large tournament on $n$ vertices contains a chain of length at least $\lfloor\log_2 n\rfloor+b$. Indeed, take $k=\lfloor\log_2 n\rfloor+b$ and use $f(k)\le 2^{-b}2^k\le n$.

\newpage
\section{What the Ramsey argument gives}\label{ramsey}
I first tried to adapt the arguments of Thomason~\cite{Tho}, Conlon~\cite{Con} and Sah~\cite{Sah} for diagonal Ramsey numbers. The curious thing is how far one can get. In tournaments the triangle count works beautifully, and the same calculation extends to chains of any length. Each time, the answer is precisely $2^{k-1}$. Where did the saving go?

\subsection{The small term in the binomial coefficient}
Write $R(a,b)$ for the ordinary two-colour Ramsey number, with red target $a$ and blue target $b$. The Erd\H os--Szekeres bound is
\[
         R(h+1,\ell+1)\le \binom{h+\ell}{h}.
\]
Let $h,N\ge2$. Suppose a colouring of $K_N$ contains no monochromatic $K_{h+1}$. Each red edge has fewer than $R(h-1,h+1)$ common red neighbours, since a red $K_{h-1}$ there would complete the forbidden clique. The blue version has the same bound. Thus if $M$ counts monochromatic triangles,
\[
      \frac{3M}{\binom N2}\le R(h-1,h+1)-1.
\]
On the other hand, if $d_v$ are the red degrees, Goodman's count~\cite{Good} gives
\[
 M=\binom N3-\frac12\sum_v d_v(N-1-d_v)
 \ \ge\ \frac{N(N-1)(N-5)}{24}.
\]
Each nonmonochromatic triangle contributes twice to the sum. Hence there are at least $(N-5)/4$ monochromatic extensions per edge on average.

Compare the two binomial coefficients in the induction. For an edge their ratio is
\begin{equation}\label{small}
  \frac{\binom{2h-2}{h-2}}{\binom{2h}{h}}
    =\frac{h(h-1)}{2h(2h-1)}
    =\frac14\left(1-\frac{1}{2h-1}\right).
\end{equation}
The second factor is crucial. At $N=\binom{2h}{h}$ the average demanded by the triangle count exceeds the allowance for an edge by order $N/h$. Thomason's induction exploits this discrepancy to save a factor $h^{1/2-o(1)}$ over the binomial bound. The induction must also work off the diagonal, since the two parameters of the smaller Ramsey number are unequal.

For a monochromatic clique of order $2\le s\le h$, the analogous ratio is
\[
  \frac{\binom{2h-s}{h-s}}{\binom{2h}{h}}
   =2^{-s}\prod_{j=0}^{s-1}\left(1-\frac{j}{2h-j}\right).
\]
The relative discrepancy grows with $s$. Conlon and subsequently Sah used quasirandomness estimates to count larger cliques in a hypothetical counterexample. The saving grew to $\exp(c\log^2 h/\log\log h)$ and then to $\exp(c\log^2 h)$, for suitable $c>0$. What replaces~\eqref{small} for tournaments?

\newpage
\subsection{Three ways to extend an edge}\label{edge}
Let $T$ be a tournament on $n$ vertices with no $k$-chain, where $k\ge3$. Fix an arc $u\to v$. A third vertex $x$ can extend this edge to a chain in exactly three ways.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \dx/\name/\first/\second/\third in {0/I/x/u/v,5.0/B/u/x/v,10.0/E/u/v/x}{
 \begin{scope}[shift={(\dx,0)}]
 \foreach \pos/\lbl in {0/\first,1.47/\second,2.94/\third}{
  \edef\lettertest{\lbl}\def\letterx{x}
  \ifx\lettertest\letterx\node[av] at (\pos,0) {$\lbl$};\else\node[vtx] at (\pos,0) {$\lbl$};\fi}
 \draw[edge] (.4,0)--(1.07,0);
 \draw[edge] (1.87,0)--(2.54,0);
 \draw[edge] (.29,.25) to[bend left=31] (2.65,.25);
 \node[lab] at (1.47,-.75) {$x\in \name(u,v)$};
 \end{scope}}
\end{tikzpicture}
\figtext{\figuretag{1}The common in-neighbours, the vertices between $u$ and $v$, and the common out-neighbours. The fourth possibility, $v\to x\to u$, gives a directed triangle.}
\end{center}
\noindent
Each of $I(u,v), B(u,v), E(u,v)$ has at most $f(k-2)-1$ vertices. For instance, a $(k-2)$-chain in $B(u,v)$ fits between $u$ and $v$. If $T_3$ denotes the number of transitive triples, then
\begin{equation}\label{three}
  \sum_{u\to v}|I(u,v)|=\sum_{u\to v}|B(u,v)|
      =\sum_{u\to v}|E(u,v)|=T_3 .
\end{equation}
Indeed, write the triple as $a\to b\to c$ with $a\to c$. It contributes once at $bc$, once at $ac$ and once at $ab$, respectively.

Here is the analogue of Goodman's formula. Counting each transitive triple at its source and completing the square gives
\begin{equation}\label{good}
 T_3=\sum_x\binom{d^+(x)}2
    =\frac{n(n-1)(n-3)}8
       +\frac12\sum_x\left(d^+(x)-\frac{n-1}2\right)^2.
\end{equation}
Consequently, for $n\ge2$,
\[
    \frac{n-3}{4}\le \frac{T_3}{\binom n2}\le f(k-2)-1,
    \qquad\text{so}\qquad n+1\le4f(k-2).
\]
At $n=f(k)-1$ this reads $f(k)\le4f(k-2)$. Even the constant terms agree with two iterations of~\eqref{stearns}. In place of~\eqref{small} we have $2^{k-3}/2^{k-1}=1/4$.

\topic{The equality case}
If $n=2^{k-1}-1$, every vertex would have indegree and outdegree $2^{k-2}-1$, and every edge would satisfy
\[
   |I(u,v)|=|B(u,v)|=|E(u,v)|=2^{k-3}-1 .
\]
The remaining class, which closes a cycle, would have size $2^{k-3}$. Thus the count tells us something even about the vertices it discarded. For $k=4$ this is exactly what happens in the tournament on seven vertices. We shall return to the extra vertex in the fourth class.

\topic{A first higher-order test}
Take $k\ge4$. Each pair in $B(u,v)$ can be ordered in just one way, so counting four-chains by their endpoints and using convexity gives, for $T_3>0$,
\[
 T_4=\sum_{u\to v}\binom{|B(u,v)|}{2},
 \qquad
 \frac{T_4}{T_3}\ge\frac12\left(\frac{T_3}{\binom n2}-1\right)
                \ge\frac{n-7}{8}.
\]
Counting by the first three vertices gives $T_4/T_3\le f(k-3)-1$, so $n+1\le8f(k-3)$. If $T_3=0$ then $n\le3$ and this is automatic.

\newpage
\subsection{Counting chains of every length}\label{counts}
The natural next attempt is to replace the edge by a long chain. There are now many possible places for a new vertex. In fact, every one of them gives the same first \emph{and} second moments.

Let $T_s$ count the $s$-chains in $T$, with $T_0=1$. Put $\ell=\max\{s:T_s>0\}$ and $q_s=T_{s+1}/T_s$ for $0\le s\le\ell$. For a chain $A=(a_1,\ldots,a_s)$ and $0\le i\le s$, let $X_i(A)$ be the number of vertices $x$ outside $A$ with
\[
      a_1,\ldots,a_i\ \longto\ x\ \longto\ a_{i+1},\ldots,a_s.
\]
We call this the $i$th gap. The last gap is the common out-neighbourhood of $A$. For $s=0$ there is one gap, containing the whole tournament.

\begin{lemma}[Insertion counts]\label{insert}
For a uniformly chosen $s$-chain $A$ and each fixed gap $i$,
\begin{equation}\label{moments}
     \E X_i=q_s,\qquad \E\binom{X_i}{2}=\frac{T_{s+2}}{T_s}.
\end{equation}
In particular, whenever $s<\ell$,
\begin{equation}\label{var}
     2(q_{s+1}+1)=q_s+1+\frac{\Var X_i}{q_s}.
\end{equation}
\end{lemma}
\begin{proof}
Delete position $i+1$ from an $(s+1)$-chain. This is a bijection with pairs consisting of an $s$-chain and a vertex in its $i$th gap. For the second identity delete positions $i+1$ and $i+2$ from an $(s+2)$-chain. Any two vertices in the same gap can be inserted together, and the edge between them specifies their order. Thus we count unordered pairs. For $s<\ell$ use $\E X_i^2=2q_sq_{s+1}+q_s$ to get~\eqref{var}.
\end{proof}

It follows that $2^s(q_s+1)$ is nondecreasing, starting at $n+1$ and ending at $2^\ell$, since $q_\ell=0$. On the other hand, a $(k-s)$-chain in \emph{any} gap completes a $k$-chain. For every $s\le\ell$ this gives
\begin{equation}\label{sandwich}
       \frac{n+1}{2^s}\le q_s+1=\E(X_i+1)
             \le \max_A(X_i(A)+1)\le f(k-s).
\end{equation}
Set $n=f(k)-1$. For $1\le s<k$ we obtain $f(k)\le 2^s f(k-s)$, exactly $s$ iterations of~\eqref{stearns}. For $s>\ell$ use $n+1\le 2^\ell$. In a random tournament a new vertex fits a prescribed gap with probability $2^{-s}$, precisely the ratio $2^{k-s-1}/2^{k-1}$.

Multiplying the lower bounds on the $q_j$ gives Moon's bound~\cite[Theorem~12]{Moon}
\[
        T_s\ge\prod_{j=0}^{s-1}\left(\frac{n+1}{2^j}-1\right)
        \qquad(n>2^{s-1}-1).
\]
At $n=2^{k-1}-1$ the last factor for $T_k$ is zero. But~\eqref{sandwich} says more. In any $k$-chain-free tournament with $n=2^{k-1}-1-\Delta$, in \emph{each} prescribed gap
\[
        0\le\E\big[2^{k-s-1}-1-X_i\big]\le \Delta/2^s.
\]
Thus a bound with no saving has given us a statement about near equality.

\newpage
\section{The vertices that fail to extend a chain}\label{profiles}
Here is the question that changes the argument. Suppose we know the size of the last gap of a chain, and also the sizes of the last gaps of all its subchains. How much do we know about the vertices \emph{outside} that gap?

For a $t$-chain $A=(a_1,\ldots,a_t)$ and a vertex $x$ outside $A$, write
\[
                  M_A(x)=\{i\in[t]:x\to a_i\}.
\]
We say $x$ \emph{misses} these positions. These are exactly the vertices of $A$ that must be deleted to put $x$ at the end.
\begin{center}
\begin{tikzpicture}[x=1.50cm,y=1.12cm]
 \foreach \i in {1,3,4,6,7,8} \node[vtx] (a\i) at (\i,0) {$a_{\i}$};
 \foreach \i in {2,5} \node[miss] (a\i) at (\i,0) {$a_{\i}$};
 \foreach \i [evaluate=\i as \j using int(\i+1)] in {1,...,7} \draw[edge] (a\i)--(a\j);
 \node[av] (x) at (4.5,-1.68) {$x$};
 \foreach \i in {1,3,4,6,7,8} \draw[edge,draw=teal!85,line width=.65pt] (a\i)--(x);
 \foreach \i in {2,5} \draw[edge,draw=rust,line width=1.15pt] (x)--(a\i);
 \node[anchor=west,text=rust] at (5.48,-1.81) {$M_A(x)=\{2,5\}$};
\end{tikzpicture}
\figtext{\figuretag{2}After deleting $a_2$ and $a_5$ all six remaining vertices point to $x$. Within $A$ we draw only consecutive edges.}
\end{center}

\topic{Where the extra one goes}
For $D\subseteq[t]$ let $A-D$ denote the subchain obtained by deleting the positions in $D$, and put
\[
       W_D=1+|\Nout(A-D)|,\qquad \Nout(\varnothing)=V(T).
\]
Keep the vertices of $A$ in our count. For each real vertex $x$ let $M_A(x)$ consist of all $i$ for which $a_i$ does not point to $x$. Thus $M_A(a_i)=\{i,i+1,\ldots,t\}$, since there are no loops. Adjoin one formal point $\ast$ with $M_A(\ast)=\varnothing$. In effect we have added one representative of each of the $t+1$ gaps to the outside vertices. Now, exactly,
\begin{equation}\label{zeta}
       W_D=\#\{x\in V(T)\cup\{\ast\}:M_A(x)\subseteq D\}.
\end{equation}
Indeed, for a real vertex the condition says that every retained vertex points to it. The formal point always qualifies.

\topic{An exact thought experiment}
Suppose $n=2^{k-1}-1$ and there is no $k$-chain. By~\eqref{sandwich} the mean and maximum agree in every gap at every level up to $k-1$, so $W_D=2^{|D|}L$ with $L=2^{k-t-1}$. Inclusion--exclusion in~\eqref{zeta} gives, for \emph{every} $S\subseteq[t]$,
\begin{equation}\label{uniform}
   \#\{x:M_A(x)=S\}=\sum_{D\subseteq S}(-1)^{|S|-|D|}W_D
          =(2-1)^{|S|}L=L .
\end{equation}
Among the outside vertices each final segment, including the empty one, occurs $L-1$ times. Every other pattern occurs $L$ times. Write each pattern as a word with a $1$ in the missed positions. For an edge, the words $00,01,11$ each lose a representative. The cycle word $10$ keeps all $L$, explaining the extra vertex in Section~\ref{edge}.

\newpage
\subsection{The four discarded vertices}\label{four}
We can see~\eqref{uniform} in full in the seven-vertex example. Take the chain $A=(0,1,2)$, so $t=3$ and $L=1$. The following table lists the eight patterns.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}cc@{\hskip 1cm}cc@{}}
\toprule
\multicolumn{2}{c}{\textcolor{slate}{Final segments}}&
\multicolumn{2}{c}{\textcolor{teal}{Other patterns}}\\
\cmidrule(r){1-2}\cmidrule(l){3-4}
$x$ & word &$x$ & word\\ \midrule
$\ast$ & $\mathtt{000}$ & $3$ & $\mathtt{100}$\\
$2$    & $\mathtt{001}$ & $4$ & $\mathtt{010}$\\
$1$    & $\mathtt{011}$ & $5$ & $\mathtt{101}$\\
$0$    & $\mathtt{111}$ & $6$ & $\mathtt{110}$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
All four gaps of $A$ are empty. Nevertheless the four vertices that cannot be inserted into $A$ are completely accounted for by counts of insertions into its subchains.

One can try to rule out equality on fifteen vertices by fitting together the seven-vertex neighbourhoods. Each in- and out-neighbourhood would itself have no four-chain. Inside each of these neighbourhoods, the seven out-neighbourhoods would be triples, with each pair in exactly one triple by Section~\ref{edge}. In other words, each would carry a Fano plane.

Reid and Parker's theorem already excludes equality on fifteen vertices. But even a complete classification of the exact examples would leave the asymptotic difficulty. The ratio $f(k)/2^k$ could conceivably settle down to a very small positive constant. How do we exploit the local counts without having to fit together approximate copies of these designs?

\topic{Sharing the deletions}
If $B$ is a chain disjoint from $A$, delete from $A$ all positions missed by at least one vertex of $B$, then append $B$. All edges between the two pieces now point forwards. The resulting length is
\begin{equation}\label{gain}
         t+\gain_A(B),\qquad
         \gain_A(B)=|B|-\left|\bigcup_{x\in B}M_A(x)\right|.
\end{equation}
For instance, if $m$ disjoint pairs of positions each supply three vertices, the cost is $2m$. If the $3m$ vertices form a chain, the gain is $m$. The three vertices from a given pair need not be consecutive in that chain.

\topic{Why one position can fail}
With one missed position, arbitrarily many positions need not give an arbitrarily large gain. Put $h$ vertices labelled $1,\ldots,h$ over each position. At the same position let the smaller label beat the larger, and at different positions let the larger beat the smaller. Order copies of the same label by position.

In any chain, consider a vertex of label $a$ that is followed by a vertex of label $b$ at its own position. Then $a<b$, so this $b$ beats every other copy of $a$. Our chosen vertex must be the first occurrence of $a$ in the chain. Thus all but the last vertex at each position have distinct labels in $[h-1]$. The gain is at most $h-1$, independently of the number of positions. We will see what happens when this reversal is attempted in two directions at once.

\newpage
\section{Two missed positions}\label{pairs}
Suppose, contrary to Theorem~\ref{main}, that the nonincreasing sequence $f(j)/2^j$ has a positive limit $\alpha$. Choose $r$ so large that
\begin{equation}\label{choice}
       L:=\alpha 2^r\ge32,\qquad
       \alpha 2^j\le f(j)\le1.01\alpha 2^j\quad(j\ge r).
\end{equation}
From now on $r$ is fixed and $k$ tends to infinity. Take a tournament $T$ on $n=f(k)-1$ vertices with no $k$-chain. We are going to start with a chain of length $t=k-r$ and gain $r$ vertices.

The important comparison is now between $f(k)/2^t$ and $f(r)$. Both lie between $L$ and $1.01L$. So the two ends of~\eqref{sandwich} almost coincide at level $t$, however small $\alpha$ is. The same holds one and two levels earlier.

\begin{prop}\label{many}
Some $t$-chain $A$ has the following property. For at least half the pairs $\{i,j\}\subseteq[t-1]$, there are at least thirteen distinct vertices $x$ outside $A$ with $M_A(x)=\{i,j\}$.
\end{prop}

\noindent
Here is the calculation to keep in mind. The last gap of $A$ should have size about $L$. Deleting either position doubles this number, and deleting both quadruples it. The vertices that need \emph{both} deletions should therefore number about
\[
                  4L-2L-2L+L=L.
\]
There is one difficulty. After we delete two prescribed positions from a uniform chain, the shorter chain need no longer be uniform.

\begin{proof}
We have $2^\ell\ge n+1\ge 2^t L$ by Lemma~\ref{insert}, so $t$-chains exist. Write $\mu_s=\alpha 2^{k-s}$, which is $L,2L,4L$ at $s=t,t-1,t-2$, respectively. For $s\in\{t,t-1,t-2\}$, a uniform $s$-chain $C$ and any gap $i$,~\eqref{sandwich} and~\eqref{choice} give
\begin{equation}\label{cap}
       \E(X_i(C)+1)\ge\mu_s,\qquad X_i(C)+1\le1.01\mu_s
                  \quad\text{for every }C .
\end{equation}
Thus the nonnegative deficit in the last gap,
\[
       d(C)=1.01\mu_s-\big(1+|\Nout(C)|\big),
\]
has expectation at most $0.01\mu_s$.

\topic{The cost of prescribing the deletions}
Fix $1\le i<j<t$ and choose a uniform $t$-chain $A$. A given $(t-2)$-chain $C$ has at most
\[
       (1.01\mu_{t-2}-1)(1.01\mu_{t-1}-1)
\]
preimages under $A\mapsto A-\{i,j\}$. Indeed, first insert at position $i$ and then at position $j$. At each step the gap is prescribed. The average number of preimages over all $C$ is
\[
       T_t/T_{t-2}=q_{t-2}q_{t-1}
           \ge(\mu_{t-2}-1)(\mu_{t-1}-1).
\]
Since $(1.01u-1)/(u-1)\le1.02$ for $u\ge2$, the maximum is less than twice the average.

\newpage
To spell this out, let $p(C)$ be the number of preimages of $C$. For every nonnegative function $g$ of the shorter chain we have
\[
   \E g(A-\{i,j\})=\sum_C \frac{p(C)}{T_t}g(C)
                    \le\frac{2}{T_{t-2}}\sum_Cg(C).
\]
Taking $g=d$ gives
\begin{equation}\label{bias}
   \E d(A-\{i,j\})\le 2(0.01)(4L)=0.08L,
       \qquad \E d(A)\le0.01L .
\end{equation}

\topic{Counting the exact misses}
Abbreviate $W_{\{i,j\}}$ to $W_{ij}$ and similarly for singletons. Since $i,j<t$, no final segment equals $\{i,j\}$. Thus no formal point or vertex of $A$ contributes to the count below. By~\eqref{zeta},
\begin{align*}
 P_{ij}(A)&:=\#\{x\notin A:M_A(x)=\{i,j\}\}\\
          &=W_{ij}-W_i-W_j+W_\varnothing\\
          &\ge \big(4.04L-d(A-\{i,j\})\big)-2.02L-2.02L
                     +\big(1.01L-d(A)\big)\\
          &=1.01L-d(A-\{i,j\})-d(A).
\end{align*}
The two single-deletion terms have the favourable sign, so their pointwise upper bounds suffice. By~\eqref{bias} and Markov's inequality, the sum of the two deficits exceeds $L/2$ with probability at most $0.18$. Otherwise $P_{ij}(A)\ge 0.51L>13$. Averaging over pairs proves the proposition.
\end{proof}

\subsection{From a dense graph to an array}\label{dense}
Form a graph on the first $t-1$ positions of this one chain $A$. Join $i$ to $j$ if $P_{ij}(A)\ge13$. This graph has density at least $1/2$, so it contains $K_{X,Y}$ for any fixed $X,Y$ once $k$ is sufficiently large.

For completeness, put $N=t-1$ and choose $Y$ vertices independently with replacement. The expected number of common neighbours is
\[
            \sum_v\left(\frac{\deg(v)}N\right)^Y
              \ge N\left(\frac{N-1}{2N}\right)^Y .
\]
The probability of a repetition is at most $\binom Y2/N$, so these choices contribute at most $\binom Y2$ to the expectation. Thus some $Y$ distinct vertices have at least $X$ common neighbours when $N$ is large.

Write $U,V$ for the two parts of the complete bipartite graph. Put thirteen vertices missing exactly $\{i,j\}$ into cell $(i,j)$ of $U\times V$. Different cells are disjoint because the misses are exact. A chain $B$ in this array that meets $b$ rows and $d$ columns satisfies
\begin{equation}\label{price}
                    \gain_A(B)=|B|-b-d .
\end{equation}
The orientations among all these vertices are still completely arbitrary. The rest of the proof concerns only that tournament and the coordinates of its vertices.

\newpage
\section{The array lemma}\label{sectionarray}
\begin{lemma}\label{array}
For every $m\ge3$ there are integers $X,Y$ with the following property. Place thirteen vertices of a tournament in each cell of an $X\times Y$ array, with all vertices distinct. Then at least one of the following occurs.
\begin{enumerate}[label=\textup{(\roman*)},topsep=4pt,itemsep=3pt]
\item There is a $2m$-chain on $m$ rows and at most two columns, or on $m$ columns and at most two rows.
\item There is a $3m$-chain on $m$ rows and $m$ columns.
\end{enumerate}
\end{lemma}
\noindent
The two possibilities give gains of at least $m-2$ and $m$, respectively, in~\eqref{price}. The first uses a thin rectangle. The second uses a single diagonal of a square, with three vertices in each of its cells.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \dx/\type in {0/0,7.2/1}{
 \begin{scope}[shift={(\dx,0)}]
 \foreach \i in {1,...,4}{
  \foreach \j in {1,...,4}{
   \pgfmathtruncatemacro{\used}{(\type==0 ? (\j==1 || \j==3) : (\i+\j==5))}
   \begin{scope}[shift={({1.12*\j},{-.56*\i})}]
   \ifnum\used=1
     \fill[teal!7] (-.56,-.28) rectangle (.56,.28);
     \ifnum\type=0
       \fill[teal] (0,0) circle (2.25pt);
     \else
       \foreach \a/\clr in {-.27/teal,0/rust,.27/gold}\fill[\clr] (\a,0) circle (2.25pt);
     \fi
   \fi
   \draw[soft] (-.56,-.28) rectangle (.56,.28);
   \end{scope}
  }}
 \ifnum\type=0\node[lab] at (2.8,-2.98) {$8-(4+2)=2$};
 \else\node[lab] at (2.8,-2.98) {$12-(4+4)=4$};\fi
 \end{scope}}
\end{tikzpicture}
\figtext{\figuretag{3}The two outcomes for $m=4$. Dots indicate the vertices used. On the left the two vertices in a row may also come from the same cell.}
\end{center}

\subsection{Making the comparisons uniform}
We first use only the elementary finite Ramsey theorem for pairs. Recall its short proof. In a $q$-edge-colouring of a complete graph, choose a vertex and keep a largest monochromatic neighbourhood of that vertex. Repeat inside the retained set, which has size at least $(n-1)/q$ if we started the step with $n$ vertices. Starting sufficiently large, we can make $q(h-1)+1$ choices. Some $h$ chosen vertices retained the same colour, and all edges between them have this colour.

Label the vertices of each cell $1,\ldots,13$ in any order. For any two rows and two columns, record the entire tournament on the resulting four cells, remembering the label and corner of each vertex. There are finitely many such patterns.

Choose $Y$ large enough that for each fixed row pair, Ramsey's theorem gives $m+1$ columns on which all column pairs have the same pattern. Choose one such set of columns for every row pair. Colour the row pair by the chosen set \emph{together with} its common pattern. Now the number of colours is bounded in terms of $Y$, so we may choose $X$ large enough to obtain $m+1$ rows of the same colour. On this square all rectangles have the same pattern.

Discard the last row and the last column. In the remaining $m\times m$ array the edge between two vertices depends only on their labels and the comparisons of their row and column indices, including equality. For example, two cells in the same row can always be put in the top row of a rectangle by using the spare row. The spare column works in the same way. Using both settles comparisons within a single cell.

\newpage
\subsection{The only way to prevent two lists from merging}\label{twolists}
Consider two lists $p_1,\ldots,p_m$ and $q_1,\ldots,q_m$ of distinct vertices. Suppose that
\[
 p_i\to p_j,\quad q_i\to q_j\quad(i<j),\qquad
 p_i\to q_i\quad(1\le i\le m),
\]
and that the four-vertex pattern on $p_i,q_i,p_j,q_j$ is independent of $i<j$.

Suppose $p_i\to q_j$ for $i<j$. There is just one comparison left. If $p_j\to q_i$, all the $p$'s beat all the $q$'s. If $q_i\to p_j$, both vertices at $i$ beat both vertices at $j$. In either case the $2m$ vertices form a chain.
\begin{center}
\begin{tikzpicture}[x=1.06cm,y=1.2cm]
 \foreach \i in {1,2,3,4}{
    \node[av,minimum size=18pt] (p\i) at ({1.26*\i},0) {$p_{\i}$};
    \node[bv,minimum size=18pt] (q\i) at ({1.26*(\i+4)},0) {$q_{\i}$};
    \node[av,minimum size=18pt] (u\i) at ({1.26*(2*\i-1)},-1.12) {$p_{\i}$};
    \node[bv,minimum size=18pt] (v\i) at ({1.26*2*\i},-1.12) {$q_{\i}$};
 }
 \foreach \i/\j in {1/2,2/3,3/4}{
    \draw[edge] (p\i)--(p\j);\draw[edge] (q\i)--(q\j);
    \draw[edge] (v\i)--(u\j);}
 \draw[edge] (p4)--(q1);
 \foreach \i in {1,...,4} \draw[edge] (u\i)--(v\i);
 \node[anchor=east,lab] at (.36,0) {$p_j\to q_i$};
 \node[anchor=east,lab] at (.36,-1.12) {$q_i\to p_j$};
\end{tikzpicture}
\figtext{\figuretag{4}The two possible orders when $p_i\to q_j$ for $i<j$. Every edge points to the right in the corresponding order.}
\end{center}
\noindent
Consequently, when the union is not a chain, we have the rule
\begin{equation}\label{rule}
      \boxed{\quad p_i\to q_i\ \text{for every }i
                  \quad\Longrightarrow\quad q_j\to p_i\ \text{for }i<j .\quad}
\end{equation}
In words, the comparison between the two labels must reverse when we move the second vertex forwards. We apply this rule only to two lists running through the rows in at most two fixed columns, or through the columns in at most two fixed rows. A merger would then give Lemma~\ref{array}\textup{(i)}.

This is the reversal from the one-position construction in Section~\ref{four}. There we chose to reverse the order of the labels at different positions. Here, once the comparisons are uniform, the absence of a long chain \emph{forces} the reversal in~\eqref{rule}.

\topic{Choosing the labels}
Assume from now on that \textup{(i)} fails. Write $a_{ij}$ for the vertex with label $a$ in cell $(i,j)$. For each single label, all its copies in a column point in the same direction as the row index increases, and likewise along a row. Thus each label has one of four pairs of directions.

This is where the number thirteen enters. Since $13>4\cdot3$, four labels have the same two directions. Reverse the row order or column order as necessary to make both directions forward. The dependence on comparisons is preserved. Among the four labels in one cell there is a chain of three, since $f(3)\le4$. Call them $a,b,c$ in chain order. Then
\[
               a_{ij}\to b_{ij},\qquad a_{ij}\to c_{ij},
               \qquad b_{ij}\to c_{ij}
\]
in every cell, and each of these labels separately points forwards along each row and each column. For instance, for each $z\in\{a,b,c\}$ we have
\[
          z_{ij}\to z_{i'j}\quad(i<i'),\qquad
          z_{ij}\to z_{ij'}\quad(j<j').
\]

\newpage
\subsection{Two reversals}\label{tworeversals}
Fix two of the chosen labels, say $a$ and $b$, in their chain order. For $r<s$ and $u<v$ we claim
\begin{equation}\label{cross}
            a_{rv}\to b_{su}\qquad\text{and}\qquad a_{su}\to b_{rv}.
\end{equation}
In the upper right and lower left corners of a rectangle the original comparison is restored, whichever of the two corners supplies $a$.
\begin{center}
\begin{tikzpicture}[x=1.1cm,y=1.18cm]
\foreach \z in {0,7.1}{
 \begin{scope}[shift={(\z,0)}]
 \draw[soft,fill=ink!1,rounded corners=2pt] (-1.23,.60) rectangle (3.69,-1.86);
 \draw[soft] (1.23,.60)--(1.23,-1.86) (-1.23,-.63)--(3.69,-.63);
 \node[lab] at (-1.55,0) {$r$}; \node[lab] at (-1.55,-1.25) {$s$};
 \node[lab] at (0,.86) {$u$}; \node[lab] at (2.46,.86) {$v$};
 \node[av] (a) at (-.62,0) {$a$}; \node[bv] (b) at (.62,0) {$b$};
 \draw[edge] (a)--(b);
 \ifdim\z pt=0pt
  \node[bv] (p) at (0,-1.25) {$b$};
  \node[av] (q) at (2.46,0) {$a$};
  \draw[edge,draw=rust] (p)--(a);
  \draw[edge,draw=teal,line width=1.3pt] (q)--(p);
  \node[lab] at (1.23,-2.18) {First down, then right};
 \else
  \node[bv] (p) at (2.46,0) {$b$};
  \node[av] (q) at (0,-1.25) {$a$};
  \draw[edge,draw=rust] (p) to[bend right=32] (a);
  \draw[edge,draw=teal,line width=1.3pt] (q)--(p);
  \node[lab] at (1.23,-2.18) {First right, then down};
 \fi
 \end{scope}
}
\end{tikzpicture}
\figtext{\figuretag{5}Start with the short edge inside the top left cell. The first use of~\eqref{rule} forces the orange edge. The second forces the green edge between opposite corners.}
\end{center}

\topic{First down, then right}
Fix a column $j$. Apply~\eqref{rule} to the lists $p_i=a_{ij}$ and $q_i=b_{ij}$ as $i$ runs through the rows. We obtain
\[
                     b_{sj}\to a_{rj}\qquad\text{for every column }j.
\]
This last quantifier is the point. We now have a new pair of lists running across the array,
\[
             b_{s1},b_{s2},\ldots,b_{sm}
           \qquad\text{and}\qquad
             a_{r1},a_{r2},\ldots,a_{rm}.
\]
Each list points forwards and at each index the first vertex beats the second. If they merged we would have a $2m$-chain in two rows. So~\eqref{rule}, with $p_j=b_{sj}$ and $q_j=a_{rj}$, gives $a_{rv}\to b_{su}$.

\topic{First right, then down}
Start instead in a fixed row $i$, with $p_j=a_{ij}$ and $q_j=b_{ij}$. We get $b_{iv}\to a_{iu}$ for every row $i$. Apply~\eqref{rule} again, this time to the two columns $p_i=b_{iv}$ and $q_i=a_{iu}$. We get $a_{su}\to b_{rv}$, proving~\eqref{cross}.

Here are the four applications, with running index $\ell$. Lines one and three hold for every choice of the fixed column and row, respectively.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lcccc@{}}
\toprule
Vary & $p_\ell$ & $q_\ell$ & Input at each $\ell$ & Forced edge\\
\midrule
Row & $a_{\ell u}$ & $b_{\ell u}$ & $a_{\ell u}\to b_{\ell u}$ & $b_{su}\to a_{ru}$\\
Column & $b_{s\ell}$ & $a_{r\ell}$ & $b_{s\ell}\to a_{r\ell}$ & $a_{rv}\to b_{su}$\\
\addlinespace[3pt]
Column & $a_{r\ell}$ & $b_{r\ell}$ & $a_{r\ell}\to b_{r\ell}$ & $b_{rv}\to a_{ru}$\\
Row & $b_{\ell v}$ & $a_{\ell u}$ & $b_{\ell v}\to a_{\ell u}$ & $a_{su}\to b_{rv}$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The same reasoning applies to $(a,c)$ and $(b,c)$. We need only find many cells any two of which are the crossed corners of a rectangle.

\newpage
\subsection{The reverse diagonal}\label{reverse}
Take the $m$ cells
\[
                 (1,m),\ (2,m-1),\ \ldots,\ (m,1).
\]
If $i<j$, then $m+1-i>m+1-j$. Thus the two cells in rows $i$ and $j$ are precisely the upper right and lower left corners of an increasing rectangle. By~\eqref{cross}, \emph{every} copy of $a$ on the reverse diagonal beats \emph{every} copy of $b$ there. For two copies in the same cell this follows from the original choice of labels. The same holds for $a$ and $c$, and for $b$ and $c$.
\begin{center}
\begin{tikzpicture}[x=1.11cm,y=1.20cm]
 \foreach \i in {1,2,3,4}{
 \node[lab] at (\i,.21) {$\i$};
 \node[lab] at (.21,{.25-.72*\i}) {$\i$};
 \foreach \j in {1,2,3,4}{
 \pgfmathtruncatemacro{\diag}{\i+\j}
 \ifnum\diag=5
 \fill[teal!10] ({\i-.5},{.61-.72*\j}) rectangle ({\i+.5},{-.11-.72*\j});
 \node at (\i,{.25-.72*\j}) {\small$\textcolor{teal}{a}\,\textcolor{rust}{b}\,\textcolor{gold}{c}$};
 \fi
 \draw[soft] ({\i-.5},{.61-.72*\j}) rectangle ({\i+.5},{-.11-.72*\j});
 }}
 \foreach \s/\col/\y in {a/teal/-.49,b/rust/-1.55,c/gold/-2.61}{
 \draw[draw=\col,fill=\col!5,rounded corners=4pt] (6.25,{\y+.30}) rectangle (11.52,{\y-.30});
 \foreach \i in {1,...,4}{
 \pgfmathtruncatemacro{\j}{5-\i}
 \node[text=\col] at ({5.76+1.25*\i},\y) {$\s_{\i\j}$};
 }}
 \draw[edge] (8.9,-.81)--(8.9,-1.23);
 \draw[edge] (8.9,-1.87)--(8.9,-2.29);
 \draw[edge] (11.54,-.49) to[bend left=49] (11.54,-2.61);
\end{tikzpicture}
\figtext{\figuretag{6}Read by label. Each arrow on the right represents all sixteen edges between two sets. Within each set the copies are displayed in increasing row order. The chain order may reverse some of these lists.}
\end{center}
\noindent
For a single label the coordinate comparisons between any two of its copies in increasing row order are always $(<,>)$. Hence all $m$ copies form a chain, in increasing or decreasing row order. We may choose this order independently for each of the three labels. For example, if $m=4$ and only the $b$-copies point backwards, the complete chain is
\[
 \underbrace{a_{14},a_{23},a_{32},a_{41}}_{\text{increasing rows}},\quad
 \underbrace{b_{41},b_{32},b_{23},b_{14}}_{\text{decreasing rows}},\quad
 \underbrace{c_{14},c_{23},c_{32},c_{41}}_{\text{increasing rows}} .
\]
In general concatenating the $a$-chain, the $b$-chain and the $c$-chain gives the $3m$-chain of \textup{(ii)}. This proves Lemma~\ref{array}.\hfill$\square$

\section{Putting the chain back together}\label{finish}
\begin{proof}[Proof of Theorem~\ref{main}]
Under the assumption $\alpha>0$, choose $r$ as in~\eqref{choice}. Take $m=r+2$ in Lemma~\ref{array}. Its $X,Y$ are now fixed, so for all sufficiently large $k$ Proposition~\ref{many} and Section~\ref{dense} give the required array around a single $(k-r)$-chain $A$.

Let $B$ be the chain provided by the array lemma. Delete from $A$ the positions of every row and column used by $B$. Each surviving vertex of $A$ beats all of $B$, since every vertex of $B$ misses exactly the row and column of its cell.

In case \textup{(i)} we can append $2m$ vertices after deleting at most $m+2$ positions. In case \textup{(ii)} we can append $3m$ after deleting $2m$. Either way, by~\eqref{gain} the new chain has length at least
\[
           k-r+\min\{2m-(m+2),\,3m-2m\}=k .
\]
This contradicts the choice of $T$. Hence $\alpha=0$.
\end{proof}

\newpage
\section*{What changed in the count}
\phantomsection\addcontentsline{toc}{section}{What changed in the count}
Return to the first attempt. The triangle calculation had four classes. Three extended the edge. The fourth closed a cycle, and it was the only one with an extra vertex in the equality calculation. Its word was $10$.

For a long chain, the same distinction is much more pronounced. There are $t+1$ words corresponding to gaps, and already $\binom{t-1}{2}$ words with two ones and a final zero. None of the latter can extend the chain. Yet we can count each of them using just four ordinary extension counts, by looking at \emph{the same chain} before and after the two deletions.

The decisive difference is that we keep the positions of the two ones. A row and a column are two vertices we agree to give up. The failure of the first way to share these deletions, by merging two lists, forces the second, by reversing the comparisons twice. This is why the proof needs no information at all about the tournament between the different classes.

\topic{The limitation of a single rectangle}
One might now try to improve the Ramsey estimate in Lemma~\ref{array}. There is a reason to be wary of this route. With $L$ vertices per cell, an $X\times Y$ array admits a tournament in which every chain $C$ meeting $b$ rows satisfies
\begin{equation}\label{rectlimit}
                        |C|-b=O\big(\log_2(2YL)\big),
\end{equation}
independently of $X$. This is a variation on the one-position example in Section~\ref{four}.

Call a column and a label together a \emph{symbol}. There are $s=YL$ symbols, each occurring once in every row. Choose a tournament $H$ on the symbols. Within each row use $H$. Between different rows reverse $H$ on distinct symbols, and direct copies of the same symbol in increasing row order.

Every vertex of $C$ except the last in its row is the first occurrence of its symbol in $C$. Indeed, if $a_i$ precedes $b_i$ in row $i$, then $a\to b$ in $H$. Thus $b_i$ beats any other copy of $a$ in $C$. It follows that $|C|-b$ is at most the number of distinct symbols in $C$.

Take $H$ uniformly at random. From a chain using at least $u$ distinct symbols, select one occurrence of each of $u$ of them in chain order. This list of symbols and the partition of its indices into rows determine all $\binom u2$ edges of $H$ on those symbols. For two selected symbols the earlier beats the later in $H$ precisely when their rows agree. Thus the partition alone records everything we need about the rows. There are at most $s^u$ ordered lists and at most $u^u$ partitions, so the probability of such a chain is at most
\[
                   s^u u^u\,2^{-\binom u2}.
\]
If $u=\lceil8\log_2(2s)\rceil\le s$, this is at most $2^{u(2\log_2s-(u-1)/2)}<1$. For $u>s$ there is nothing to prove. This proves~\eqref{rectlimit}.

In particular, one side of the rectangle can be arbitrarily long without making up for the other side being short. To see why this matters, let us return to the graph of missed pairs.

\newpage
\phantomsection\addcontentsline{toc}{part}{Part II. A polynomial saving}
\lead{Part II\quad A polynomial saving}
\section{A third missed position}\label{third}
\begin{theorem}\label{poly}
There is an absolute constant $c>0$ such that
\[
                        f(k)\ll\frac{2^k}{k^c}.
\]
\end{theorem}
\noindent
In this part all logarithms are to base two. To see the scale of the problem, imagine starting with a chain of length $k-c\log k$. We would like to gain $c\log k$ vertices. Why not simply ask the array lemma for this much?

With a bounded number of vertices per cell,~\eqref{rectlimit} and its transpose show that a guaranteed gain of $m$ requires \emph{both} sides of the rectangle to have size $2^{\Omega(m)}$. But the graph on the positions in Section~\ref{dense} is only known to be dense. A graph on $N$ vertices of density at least $1/2$ need have no $K_{u,u}$ for $u=\lceil4\log N\rceil$. Indeed, in the random graph of edge probability $2/3$ the expected number of such copies is at most $N^{2u}(2/3)^{u^2}=o(1)$, and the density exceeds $1/2$ with high probability. Thus a proof that extracts one rectangle and then uses only a bounded number of witnesses per cell can guarantee at most $O(\log\log N)$ gain from density alone.

\topic{Changing what a label means}
We will use Lemma~\ref{array} only with $m=16$. This gives a fixed gain. To repeat the argument we must keep a large family of candidates, all pointing the same way relative to the chain just found. Even if we retain half the vertices in an array, we may lose half the labels in \emph{every} cell.

Now allow a third miss. For each triple $\{i,j,w\}$ that occurs as a set of misses, keep just one vertex. In a product $U\times V\times W$ of disjoint sets of positions, use $i\in U$ as row, $j\in V$ as column and $w\in W$ as label. We can choose thirteen fresh labels from the surviving triples at every round. The price is that these thirteen positions may also have to be deleted.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\labelw in {0/1,4.8/2,9.6/3}{
 \begin{scope}[shift={(\x,0)}]
 \foreach \i in {0,...,2}{
  \foreach \j in {0,...,3}{
   \draw[soft] ({.78*\j},{-.46*\i}) rectangle ++(.78,-.46);
  }}
 \draw[fill=teal!8,draw=teal] (1.56,-.46) rectangle ++(.78,-.46);
 \fill[teal] (1.95,-.69) circle(2.2pt);
 \node[lab] at (1.95,.23) {$j$};
 \node[lab] at (-.25,-.69) {$i$};
 \node[lab] at (1.56,-1.79) {$\{i,j,\textcolor{teal}{w_{\labelw}}\}$};
 \end{scope}}
\end{tikzpicture}
\figtext{\figuretag{7}Three slices of the box. The marked triples supply three labels for the same cell $(i,j)$. Each $w$ used anywhere in the array costs just one deletion.}
\end{center}

\begin{lemma}[Chains of triples]\label{triples}
Let $\mathcal F\subseteq\binom{[N]}3$ contain at least half of all triples, and put any tournament on $\mathcal F$. For some absolute $\lambda>0$ and all sufficiently large $N$, there is a chain $\mathcal C$ with
\begin{equation}\label{tripleprofit}
           g(\mathcal C):=|\mathcal C|-
                    \left|\bigcup_{e\in\mathcal C}e\right|\ge\lambda\log N .
\end{equation}
\end{lemma}
\noindent
When the triples are exact sets of misses, $g(\mathcal C)$ is precisely the gain in~\eqref{gain}. First we prove the lemma. Then we will return to the question of where to find so many triples around the same chain.

\newpage
\section{Repeating a fixed construction}\label{repeat}
We need an elementary density estimate. A \emph{box} of side $b$ in $[N]^3$ is a product of three sets of size $b$. We shall use the estimate twice, first to find a box in a family which may already be quite sparse, then to find a smaller box inside one half of the first.

\begin{lemma}\label{box}
Suppose $E\subseteq[N]^3$ has density $p=|E|/N^3$. If $b$ is a positive integer and $Np^{b^2}>b^2+b$, then $E$ contains a box of side $b$.
\end{lemma}
\begin{proof}
Sample $x_1,\ldots,x_b,y_1,\ldots,y_b$ independently and uniformly from $[N]$. For each $z$ put $F_z(x,y)=\mathbf 1_E(x,y,z)$ and $p_z=\E_{x,y}F_z(x,y)$. By convexity, the probability that all $(x_i,y_j,z)$ lie in $E$ is
\begin{align*}
  \E_{\mathbf x}\left(\E_y\prod_{i=1}^b F_z(x_i,y)\right)^b
     &\ge \left(\E_y\left(\E_x F_z(x,y)\right)^b\right)^b
      \ge p_z^{b^2}.
\end{align*}
Here we first average over the $x_i$ and then over $y$. If $Z$ is the set of $z$ for which all $b^2$ entries are present, another application of convexity gives
\[
                  \E|Z|\ge\sum_z p_z^{b^2}
                  \ge N\left(\frac1N\sum_z p_z\right)^{b^2}=Np^{b^2}.
\]
 The probability of a repetition within either list is at most $2\binom b2/N$. Such samples contribute at most $2\binom b2$ to the expectation. Some sample with no repetitions therefore has at least $b$ common choices of $z$.
\end{proof}

For an unordered family of triples we use all six orderings of each triple. The three sides of a box are then automatically disjoint, since no ordered triple has a repeated coordinate. In particular its $b^3$ entries represent distinct tournament vertices.

\subsection{Choosing a box before choosing a chain}\label{onestep}
Take $X,Y$ from Lemma~\ref{array} with $m=16$. Put $a=\max\{X,Y,13\}$ and choose a fixed $b$ with $b\,2^{-a^2}>a^2+a$. By Lemma~\ref{box}, every subset of $[b]^3$ of density at least $1/2$ contains an $X\times Y\times13$ box. Write
\[
                    \delta=\frac{1}{2b^2},\qquad K=b^3+1 .
\]

\begin{prop}\label{round}
Let $\mathcal R\subseteq\binom{[N]}3$ be a family of at least $N^{3-\delta}$ triples with a tournament on it, where $N$ is sufficiently large. There are a chain $C\subseteq\mathcal R$ with $g(C)\ge1$ and a set $\mathcal R'\subseteq\mathcal R\setminus C$ with $|\mathcal R'|\ge2^{-K}|\mathcal R|$ such that
\[
              C\longto\mathcal R'\qquad\text{or}\qquad
              \mathcal R'\longto C .
\]
\end{prop}
\noindent
An arrow between sets means that every edge goes in the indicated direction. All future chains will be chosen from $\mathcal R'$. The key point is that the fraction $2^{-K}$ depends only on the fixed array lemma, independently of $N$ and of how many times we have already applied this proposition.

\newpage
\begin{proof}[Proof of Proposition~\ref{round}]
In its ordered form $\mathcal R$ has density $p=6|\mathcal R|/N^3\ge N^{-\delta}$. Since $Np^{b^2}\ge\sqrt N$, Lemma~\ref{box} gives a box $\mathcal B$ of side $b$.

Each vertex $v\in\mathcal R\setminus\mathcal B$ specifies $b^3$ bits, one for the direction of its edge to each vertex of $\mathcal B$. Hence some family $\mathcal R'$ has the same list of bits and
\begin{equation}\label{retain}
            |\mathcal R'|\ge\frac{|\mathcal R|-b^3}{2^{b^3}}
                         \ge 2^{-K}|\mathcal R|.
\end{equation}
Here $|\mathcal R|\ge2b^3$ for large $N$. Now at least half the vertices of $\mathcal B$ beat \emph{all} of $\mathcal R'$, or at least half lose to \emph{all} of $\mathcal R'$. This is why we fixed the box first.

Inside this half take an $X\times Y\times13$ box. Forget the third coordinate for a moment, using it only to supply the thirteen vertices in each cell. Apply Lemma~\ref{array}, then charge the resulting chain for all thirteen third coordinates, even if it uses fewer.
\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lccc@{}}
\toprule
Outcome & Vertices & Positions used, at most & Gain, at least\\
\midrule
Two lists & $32$ & $16+2+13=31$ & $1$\\
Reverse diagonal & $48$ & $16+16+13=45$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
Both outcomes give the desired chain $C$ with a uniform direction to $\mathcal R'$.
\end{proof}

\subsection{Putting the chains in order}
\begin{proof}[Proof of Lemma~\ref{triples}]
Start with $\mathcal R_0=\mathcal F$, so $|\mathcal R_0|\ge N^3/16$ for large $N$. At step $i$ apply Proposition~\ref{round} to $\mathcal R_{i-1}$, producing $C_i$ and $\mathcal R_i$. We can make
\[
     h=\left\lfloor\frac{\delta\log N}{2K}\right\rfloor
     \quad\text{steps, since}\quad
     2^{-Kh}\frac{N^3}{16}\ge\frac{N^{3-\delta/2}}{16}\ge N^{3-\delta}.
\]
Indeed,~\eqref{retain} gives $|\mathcal R_i|\ge 2^{-Ki}|\mathcal R_0|$ by induction. Because $C_j\subseteq\mathcal R_i$ whenever $j>i$, each $C_i$ beats every later chain or loses to every later chain. Starting from $C_h$, put each preceding chain at the front or the back as appropriate.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
 \draw[draw=soft,fill=ink!2,rounded corners=4pt] (-.25,-.18) rectangle (11.75,1.26);
 \draw[draw=teal!60,fill=teal!4,rounded corners=4pt] (2.1,-.07) rectangle (11.52,1.15);
 \draw[draw=rust!60,fill=rust!4,rounded corners=4pt] (2.36,.035) rectangle (9.05,1.045);
 \foreach \x/\t/\col in {1/C_1/ink,3.4/C_3/rust,10.44/C_2/teal}{
  \node[fill=white,draw=\col,text=\col,rounded corners=2pt,minimum width=1.35cm,minimum height=.6cm] at (\x,.54) {$\t$};}
 \node[text=slate] at (6.8,.54) {later chains};
 \node[text=ink] at (1.55,1.72) {$C_1\to\mathcal R_1$};
 \node[text=teal] at (5.75,1.72) {$\mathcal R_2\to C_2$};
 \node[text=rust] at (9.95,1.72) {$C_3\to\mathcal R_3$};
\end{tikzpicture}
\figtext{\figuretag{8}The first three choices force the displayed order. In particular the third chain fits between the first and the second.}
\end{center}
The chains are disjoint as sets of triples. Any overlap among their missed positions only helps, since a position is deleted once. Thus their union $\mathcal C$ is a chain with
\[
    g(\mathcal C)\ge\sum_{i=1}^h g(C_i)\ge h\ge\lambda\log N,
             \qquad \lambda=\frac{\delta}{4K},
\]
for all sufficiently large $N$.
\end{proof}

\newpage
\section{Keeping the variance term}\label{variance}
In Part I we obtained nearly equal gap sizes by assuming that $f(k)/2^k$ approached a positive limit. Theorem~\ref{main} has disposed of that possibility. To get a rate we return to the identity~\eqref{var}. It keeps track of exactly how much we lost in passing from one chain length to the next.

Let $T$ be a tournament on $n$ vertices with longest chain of length $\ell$. In the notation of Section~\ref{counts}, write
\[
 Q_s=q_s+1,\qquad B_s=2^sQ_s\quad(0\le s\le\ell),\qquad
 v_s=\frac{\Var X_i}{q_s^2}\quad(0\le s<\ell).
\]
The variance is taken over a uniform $s$-chain. By Lemma~\ref{insert} it is the same for every prescribed gap $i$. The endpoints are
\[
                          B_0=n+1,\qquad B_\ell=2^\ell .
\]
We want to show that $B_s$ grows by a fixed factor at many steps. From~\eqref{var} we get
\begin{equation}\label{step}
     2Q_{s+1}=Q_s+q_s v_s,\qquad
     \frac{B_{s+1}}{B_s}=1+\frac{q_s}{q_s+1}v_s .
\end{equation}
At first sight a large $v_s$ might give very little if $q_s$ is small. But the first identity also says $q_s(1+v_s)=1+2q_{s+1}\ge1$. Consequently
\begin{equation}\label{jump}
           1+\frac{v_s}{2+v_s}\ \le\ \frac{B_{s+1}}{B_s}\ \le\ 1+v_s.
\end{equation}
This works all the way up to the last step, even when $q_{s+1}=0$.

\subsection{Deleting prescribed positions}\label{delete}
Small variance has a second consequence. It controls how far the chain left by a deletion is from uniform. Fix a gap $i$ of an $s$-chain and let $\pi$ delete position $i+1$ of an $(s+1)$-chain. Write $A_j$ for a uniform $j$-chain. For any family $\mathcal E$ of $s$-chains, counting the preimages exactly gives
\[
 \PP(\pi A_{s+1}\in\mathcal E)
  =\frac{\sum_{C\in\mathcal E}X_i(C)}{T_{s+1}}
  =\E\left[\mathbf 1_{\{A_s\in\mathcal E\}}\frac{X_i(A_s)}{q_s}\right].
\]
Subtracting $\PP(A_s\in\mathcal E)$ and applying Cauchy--Schwarz gives
\[
 \left|\E\left[\mathbf 1_{\{A_s\in\mathcal E\}}
           \left(\frac{X_i(A_s)}{q_s}-1\right)\right]\right|
  \le \left(\E\left(\frac{X_i(A_s)}{q_s}-1\right)^2\right)^{1/2}
  =\sqrt{v_s}.
\]
For $D\subseteq[t]$ with $d$ prescribed deletions and any family $\mathcal E$ of $(t-d)$-chains, we obtain
\begin{equation}\label{tv}
 \left|\PP(A_t-D\in\mathcal E)-\PP(A_{t-d}\in\mathcal E)\right|
          \le\sum_{s=t-d}^{t-1}\sqrt{v_s},\qquad |D|=d .
\end{equation}
Indeed, delete in decreasing order of position. At each step apply the one-deletion bound to the preimage of the final event under the remaining deletions. The errors add by the triangle inequality.

\newpage
\subsection{Four consecutive variances}\label{quiet}
Set $\eta=10^{-6}$. We claim that four consecutive small variances already force a logarithmic gain. The four levels correspond to deleting zero, one, two or three positions.

\begin{prop}\label{fourlevels}
Let $t<\ell$ be sufficiently large. If
\[
                 v_{t-3},\,v_{t-2},\,v_{t-1},\,v_t\le\eta,
\]
then $T$ contains a chain of length at least $t+\lambda\log(t-1)$, with $\lambda$ as in Lemma~\ref{triples}.
\end{prop}

\begin{proof}
Choose a uniform $t$-chain $A$ and fix $J\in\binom{[t-1]}3$. For $D\subseteq J$ put $d=|D|$ and recall the convention of Section~\ref{profiles},
\[
                      W_D=1+|\Nout(A-D)|.
\]
For a uniform $(t-d)$-chain the corresponding random variable has mean $Q_{t-d}$ and variance $v_{t-d}q_{t-d}^2\le\eta Q_{t-d}^2$. By Chebyshev's inequality and~\eqref{tv},
\begin{equation}\label{cheb}
 \PP\big(|W_D-Q_{t-d}|>0.01Q_{t-d}\big)
      \le \frac{\eta}{(0.01)^2}+3\sqrt{\eta}=0.013 .
\end{equation}

How do the four means compare? Reading~\eqref{jump} backwards and recalling $B_s=2^sQ_s$, we obtain
\[
          \frac{2^d Q_t}{(1+\eta)^d}\le Q_{t-d}\le2^d Q_t .
\]
The extra one in $W_D$ is useful here. It makes this comparison multiplicative even if the last gap is very small. Since $d\le3$ and $0.99/(1+\eta)^3>0.98$, with probability at least $1-8(0.013)>1/2$ we have simultaneously
\[
                  |W_D-2^{|D|}Q_t|\le0.02\cdot2^{|D|}Q_t
                      \qquad(D\subseteq J).
\]
As $t\notin J$, the set $J$ is not a final segment. Thus~\eqref{zeta} counts only genuine outside vertices when we invert it at $J$. On this event,
\begin{align*}
 \#\{x\notin A:M_A(x)=J\}
    &=\sum_{D\subseteq J}(-1)^{3-|D|}W_D\\
    &\ge\big((2-1)^3-0.02(2+1)^3\big)Q_t=0.46Q_t>0 .
\end{align*}
For clarity, the main term and the error come from the same eight quantities. The alternating signs cancel in the main term, while for the error we take absolute values.
\begin{center}
\small\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}lccccr@{}}
\toprule
Number of deletions $d$ & $0$ & $1$ & $2$ & $3$ & Total\\
\midrule
Main term in units of $Q_t$ & $-1$ & $+6$ & $-12$ & $+8$ & $1$\\
Error bound in units of $0.02Q_t$ & $1$ & $6$ & $12$ & $8$ & $27$\\
\bottomrule
\end{tabular}
\end{center}

By averaging, some $A$ realizes at least half the triples of $[t-1]$. Choose one witness per realized triple. They are distinct because the misses are exact. Apply Lemma~\ref{triples} to the tournament on these witnesses and then~\eqref{gain} to append the resulting chain.
\end{proof}

\newpage
\section{A power of \texorpdfstring{$k$}{k} from the last few levels}\label{last}
\begin{proof}[Proof of Theorem~\ref{poly}]
Take a tournament $T$ on $n=f(k)-1$ vertices with no $k$-chain. Its longest chain has length \emph{exactly} $k-1$. Indeed, adjoin one new vertex with arbitrary incident edges. A $k$-chain in the enlarged tournament must use the new vertex, and deleting it leaves a $(k-1)$-chain in $T$.

Consequently the quantity in~\eqref{step} starts at $B_0=f(k)$ and ends at $B_{k-1}=2^{k-1}$. The gap we want to prove is exactly the product
\begin{equation}\label{wholeproduct}
          \frac{2^{k-1}}{f(k)}
              =\prod_{s=0}^{k-2}\frac{B_{s+1}}{B_s}.
\end{equation}
Every factor is at least one. How many must be bounded away from one?

Set
\[
          H=\left\lfloor\frac{\lambda}{8}\log k\right\rfloor,
            \qquad \rho=1+\frac{\eta}{2+\eta}>1.
\]
Partition the last $4H$ indices $k-1-4H,\ldots,k-2$ into $H$ disjoint blocks of four. Consider any one block, say $t-3,t-2,t-1,t$. Since $k$ is sufficiently large, $t-1\ge k/2$ and
\[
             \lambda\log(t-1)\ge\frac{\lambda}{2}\log k
                         \ge4H\ge k-t .
\]
If all four variances were at most $\eta$, Proposition~\ref{fourlevels} would give a $k$-chain. Thus some $s$ in this block satisfies $v_s>\eta$ and hence $B_{s+1}/B_s\ge\rho$ by~\eqref{jump}.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \a/\j in {0/2,4.5/0,9/3}{
  \begin{scope}[shift={(\a,0)}]
   \foreach \i in {0,...,3}{
    \ifnum\i=\j
      \draw[draw=teal,fill=teal!9,rounded corners=1.2pt] (\i,0) rectangle ++(.93,.72);
      \node[text=teal] at ({\i+.465},.36) {$\ge\rho$};
    \else
      \draw[draw=soft,fill=ink!2,rounded corners=1.2pt] (\i,0) rectangle ++(.93,.72);
      \node[text=slate] at ({\i+.465},.36) {$\ge1$};
    \fi}
   \draw[slate,line width=.55pt] (0,-.10)--(0,-.23)--(3.93,-.23)--(3.93,-.10);
   \node[lab] at (1.965,-.56) {product $\ge\rho$};
  \end{scope}}
 \node[lab,anchor=south west] at (0,.8) {$s=k-13$};
 \node[lab,anchor=south east] at (12.93,.8) {$s=k-2$};
\end{tikzpicture}
\figtext{\figuretag{9}The final twelve factors in~\eqref{wholeproduct}. In each block we have marked one possible location of a large variance. Its location within the block is immaterial.}
\end{center}

\noindent
These $H$ factors are distinct. Even if every other factor in~\eqref{wholeproduct} is exactly one, we obtain
\[
 \frac{2^{k-1}}{f(k)}
   \ge\rho^H
   \ge \rho^{-1}2^{(\lambda/8)(\log k)(\log\rho)}
   =\rho^{-1} k^{(\lambda/8)\log\rho}.
\]
This proves $f(k)\ll 2^k/k^c$ with $c=(\lambda/8)\log\rho>0$.
\end{proof}

\topic{The size of the saving}
Tracing the constants through the proof gives
\[
      c=\frac{\log\!\left(1+\eta/(2+\eta)\right)}
                      {64b^2(b^3+1)},\qquad \eta=10^{-6}.
\]
The constant $b$ comes from Section~\ref{onestep} and depends only on the array lemma at $m=16$. The Ramsey numbers involved make this a very small exponent. Its independence of $k$ is what allows the gain to accumulate.

\newpage
\section*{How much longer is the chain?}
\phantomsection\addcontentsline{toc}{section}{How much longer is the chain?}
Part I gave an arbitrarily large fixed improvement over $\lfloor\log n\rfloor$. Theorem~\ref{poly} gives a chain of length at least
\[
                 \log n+c\log\log n-O(1).
\]
Indeed, write $f(k)\le C2^k/k^c$ and take $k=\lfloor\log n+c\log\log n-A\rfloor$. For $n$ sufficiently large we have $k\ge\tfrac12\log n$, and hence
\[
                 f(k)\le C2^{c-A}n\le n
\]
once $A$ is a sufficiently large absolute constant.

The proof uses logarithmically many steps twice. We can repeat the construction on triples logarithmically many times because each step leaves a constant fraction of the candidates and we can still find boxes at density $N^{-\delta}$. This tells us how many of the last levels to inspect. At those levels we must have logarithmically many increases in $B_s$. Multiplying them gives the power of $k$.

\topic{The exponential question}
There is still a large gap to the random construction of Erd\H os and Moser~\cite{EM}. On $N=\lfloor2^{(k-1)/2}\rfloor$ vertices a random tournament has expected number of $k$-chains
\[
        \binom Nk\frac{k!}{2^{\binom k2}}<1\qquad(k\ge2).
\]
In particular $f(k)>2^{(k-1)/2}$. Can one prove $f(k)\le(2-\varepsilon)^k$ for some absolute $\varepsilon>0$ and all sufficiently large $k$? In the language of~\eqref{wholeproduct} this asks for a lower bound of order $k$ on the sum of the logarithms of the successive ratios.

\end{document}